\documentclass[10pt,a4paper]{article}
\usepackage[left=23mm,right=23mm,top=21mm,bottom=23mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Sokal's spectral conjecture for lattice two-point functions},
  pdfauthor={Giorgio Angelotti},
  pdfsubject={A Euclidean lower bound for two-point energies from reflection positivity},
  pdfkeywords={reflection positivity, lattice fields, spectral condition, transfer matrix}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\acosh}{arcosh}
\title{Sokal's spectral conjecture for lattice two-point functions}
\author{Giorgio Angelotti}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\Large\bfseries\@title\par}\vspace{6pt}
    {\large\@author\par}\vspace{1pt}
    {\small\href{https://orcid.org/0000-0002-1878-5833}{ORCID 0000-0002-1878-5833}\par}
  \end{center}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {2ex \@plus .5ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\allowdisplaybreaks[1]
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\maketitle
\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}

\begin{abstract}
Sokal conjectured that the energy gap of a lattice two-point function
admits a lower bound tending to the Euclidean norm of the physical
momentum. Separate bounds on the components give only the largest
absolute component. We prove the conjecture by holding the preceding
components fixed as we pass from an axial reflection plane to a
diagonal one and back. The previous bound restricts the interval of
possible transfer parameters. We quantify the loss in this step and
show that it vanishes after rescaling. At fixed physical momentum $P$,
the bound tends to $\sqrt{M^2+|P|^2}$ if a lower bound on the mass
gap in physical units tends to $M$. We assume a bounded, normalized
kernel with coordinate symmetry and reflection positivity in axial site,
axial bond and diagonal site planes. At fixed momentum we assume a
positive mass gap at each spacing. The joint spectral
bound also holds at zero mass.
\end{abstract}

\section{The question and the bounds}\label{sec:question}
A lattice singles out its coordinate axes. Can reflection in lattice
planes nevertheless force a Euclidean lower bound on energy?
Sokal posed this question for the two-point function as a step toward
Euclidean invariance and reported preliminary work with Wightman using
diagonal reflections \cite[\S5, item~2, pp.~374--375]{Sokal1982}.
Take two unit momentum components with all others zero and a mass lower
bound of zero. Separate estimates give a limiting bound of one. The
Euclidean bound is $\sqrt2$. We use the first estimate in deriving the second.

\subsection{The lattice kernel}\label{sec:hyp}
Fix an integer $d\ge2$. Write a lattice point as $(n,y)\in
\mathbb Z\times\mathbb Z^{d-1}$, with time coordinate $n$ and transverse
coordinates $y_i$, $1\le i\le d-1$. Let $e_0$ be the unit time step.
For $1\le i<d$, let $e_i$ be the $i$th transverse unit step, also
viewed in $\mathbb Z^d$ by inserting a zero time coordinate. Let $G:\mathbb Z^d\to\mathbb C$ be bounded,
with $G(0,0)=1$. Assume invariance under $n\mapsto-n$ and under
exchange of $n$ with each $y_i$.

For a reflection $\theta$ and a half-lattice $H$, we use reflection
positivity in the two-point form of the classical tests
\cite[\S3, cases 1 and 5, pp.~7, 9]{FILS}. We require that for every integer $N\ge1$, points $a_1,\ldots,a_N\in H$
and coefficients $c_1,\ldots,c_N\in\mathbb C$,
\begin{equation}\label{rp}
 \sum_{j,k=1}^N c_j\overline{c_k}\,G(a_j-\theta a_k)\in[0,\infty).
\end{equation}
The pairs $(\theta,H)$ are those of Sokal, with unlisted coordinates
fixed and the last row imposed for each $i$
\cite[p.~328, condition~(l), and p.~329, opening remark]{Sokal1982}.
\[
\begin{array}{lll}
 \text{Plane}&\text{Reflection}&\text{Half-lattice}\\[2pt]
 \text{Axial site}& n\mapsto -n & n\ge0\\
 \text{Axial bond}& n\mapsto 1-n & n\ge1\\
 \text{Diagonal site}&(n,y_i)\mapsto(-y_i,-n)&n+y_i\ge0 .
\end{array}
\]

\paragraph{Application to Sokal's field.}
Let $\langle\cdot\rangle$ denote expectation for Sokal's infinite-volume
real scalar field $(\varphi_a)_{a\in\mathbb Z^d}$ with
$0<\langle\varphi_0^2\rangle<\infty$.
Translation and coordinate symmetries
\cite[p.~327, (a)--(b), and p.~328, (2.28)]{Sokal1982}
pass to $G(a)=\langle\varphi_0\varphi_a\rangle/\langle\varphi_0^2\rangle$
for $a\in\mathbb Z^d$.
By Cauchy--Schwarz,
\[
 |G(a)|\le
 \frac{\langle\varphi_0^2\rangle^{1/2}\langle\varphi_a^2\rangle^{1/2}}
 {\langle\varphi_0^2\rangle}=1.
\]
For $B>0$ put $\varphi_a^{(B)}=\varphi_a e^{-\varphi_a^2/B^2}$.
Sokal's condition~(l) applies to the bounded continuous observable
$\sum_{j=1}^N c_j\varphi_{a_j}^{(B)}$ on $H$. The truncated fields converge pointwise,
and each product is bounded by
$|\varphi_{a_j}\varphi_{\theta a_k}|$, integrable by Cauchy--Schwarz. Dominated convergence
\cite[Theorem~3.31]{Axler} and translation invariance give
\begin{align*}
 \sum_{j,k=1}^N c_j\overline{c_k}\,G(a_j-\theta a_k)
 &=\frac{\sum_{j,k=1}^N c_j\overline{c_k}
     \langle\varphi_{a_j}\varphi_{\theta a_k}\rangle}{\langle\varphi_0^2\rangle}\\
 &=\frac{1}{\langle\varphi_0^2\rangle}
   \lim_{B\to\infty}\sum_{j,k=1}^N c_j\overline{c_k}
     \langle\varphi_{a_j}^{(B)}\varphi_{\theta a_k}^{(B)}\rangle
 \ge0 .
\end{align*}

\subsection{From the joint spectrum to physical momentum}
Let $\mathrm i$ be the imaginary unit and $\mathbb T=\mathbb R/(2\pi\mathbb Z)$
the circle of angles. For $p\in\mathbb T^{d-1}$ write
$p\cdot y=\sum_{i=1}^{d-1}p_i y_i$ modulo $2\pi$. All measures are Borel measures.
The support of a positive measure consists of the points whose every
open neighborhood has positive measure. We take $0^0=1$, $e^{-\infty}=0$,
$-\log0=+\infty$ and $\inf\varnothing=+\infty$.
Write $\acosh$ for the inverse of $\cosh$ restricted to $[0,\infty)$.

\begin{theorem}[Joint spectrum]\label{thm:joint}
Let $G$ satisfy the kernel assumptions of Section~\ref{sec:hyp}. There is a probability
measure $\mu$ on $[0,1]\times\mathbb T^{d-1}$ with transfer parameter
$\lambda$ and momentum $p$ such that
\begin{equation}\label{axial}
 \begin{aligned}
 G(n,y)&=\int\lambda^{|n|}e^{\mathrm i p\cdot y}\,d\mu(\lambda,p),\\
 e^{-m}:=\lim_{n\to\infty}|G(n,0)|^{1/n}
 &=\max\{\lambda:(\lambda,p)\in\supp\mu\}.
 \end{aligned}
\end{equation}
Here $m\in[0,\infty]$ is the mass gap in the time direction
\cite[p.~329, (2.35)--(2.36)]{Sokal1982}.
Fix a finite lower bound $0\le m_0\le m$. For an integer $0\le k\le d-1$
choose an ordered list $i_1,\ldots,i_k$ of distinct transverse indices.
At momentum $p$ define
\begin{equation}\label{rec}
 \begin{aligned}
 s_0&=\cosh m_0-1,\\
 s_j&=1-\cos p_{i_j}
       +4\bigl(\sqrt{1+s_{j-1}/2}-1\bigr),\qquad 1\le j\le k .
 \end{aligned}
\end{equation}
For every $(\lambda,p)\in\supp\mu$ the energy $E=-\log\lambda$
satisfies $E\ge\acosh(1+s_k)$, including when $m=0$.
\end{theorem}

Even if $[0,1]\times\{p\}$ has zero $\mu$-measure, we can construct a
spectral measure at $p$ from the Fourier series. Here we use Sokal's
assumption $m>0$ and his Fourier convention
\cite[p.~329, before (2.37), and p.~328, (2.31)]{Sokal1982}.

\begin{theorem}[Fixed momentum]\label{thm:point}
Under the hypotheses of Theorem~\ref{thm:joint}, assume $m>0$.
Then $G$ is absolutely summable. For every $p\in\mathbb T^{d-1}$ and
$n\in\mathbb Z$ the partial Fourier transform
$H_n(p)=\sum_{y\in\mathbb Z^{d-1}}G(n,y)e^{-\mathrm i p\cdot y}$
is nonnegative. For $t\in\mathbb T$ the full Fourier transform admits
Sokal's representation \cite[p.~329, (2.37)]{Sokal1982}
\begin{equation}\label{sokal-rep}
 \widehat G(t,p)=\sum_{n\in\mathbb Z}H_n(p)e^{-\mathrm i nt}
 =c_p+\int_{(0,\infty)}\frac{d\rho_p(a)}{1-\cos t+a},
\end{equation}
where $c_p\ge0$ and $\rho_p$ is a positive measure.
For every such representation, $a\ge\cosh m-1$ on $\supp\rho_p$,
with $\cosh(+\infty)=+\infty$. The energy gap $\omega(p)$ at $p$
\cite[p.~375, item~2]{Sokal1982} is independent of the representation.
For any list in \eqref{rec} of Theorem~\ref{thm:joint},
\begin{equation}\label{omega}
 \omega(p):=\inf_{a\in\supp\rho_p}\acosh(1+a)
 =-\log\left(\lim_{n\to\infty}H_n(p)^{1/n}\right)
 \ge \acosh(1+s_k).
\end{equation}
\end{theorem}

For Sokal's field, normalization divides both $c_p$ and $\rho_p$ by
$\langle\varphi_0^2\rangle>0$, preserving the support in
Theorem~\ref{thm:point}, \eqref{omega}. Theorem~\ref{thm:joint}
gives $G(n,0)\ge0$. The inverse exponential correlation length of
the original field \cite[p.~329, (2.35)--(2.36)]{Sokal1982}
therefore agrees with $m$ in \eqref{axial}, since
\begin{align*}
 \lim_{n\to\infty}-\frac1n\log\langle\varphi_0\varphi_{ne_0}\rangle
 &=\lim_{n\to\infty}\left(-\frac{\log\langle\varphi_0^2\rangle}{n}
                    -\log\bigl(G(n,0)^{1/n}\bigr)\right)\\
 &=-\log e^{-m}=m .
\end{align*}

\begin{corollary}[Sokal's two-point bound]\label{cor:scale}
Let $(G_\ell)$ be a family indexed by lattice spacings $\ell\downarrow0$.
Assume each $G_\ell$ satisfies the hypotheses of Theorem~\ref{thm:point} with mass gap $m_\ell>0$
and energy gap $\omega_\ell$. Choose finite $0\le m_0(\ell)\le m_\ell$
such that $m_0(\ell)/\ell\to M<\infty$. Fix a physical momentum
$P\in\mathbb R^{d-1}$ with $|P|^2=\sum_{i=1}^{d-1}P_i^2$.
Use $m_0(\ell)$, $p=\ell P$ modulo $2\pi$ and all $d-1$ indices
in any fixed order in Theorem~\ref{thm:joint}, \eqref{rec}. Then
\begin{equation}\label{physical}
 \liminf_{\ell\downarrow0}\frac{\omega_\ell(\ell P)}{\ell}
 \ \ge\ \lim_{\ell\downarrow0}
 \frac{\acosh(1+s_{d-1})}{\ell}
 =\sqrt{M^2+|P|^2}.
\end{equation}
\end{corollary}
Taking $m_0(\ell)=0$ gives Sokal's $|P|$ bound even if $m_\ell$ tends
to zero. Only the explicit lower bound is asserted to converge.

The key question is how much of $s_{j-1}$ survives in $s_j$.
For given earlier components, $s_{j-1}$ limits the values of $\lambda$
that can occur. We use this restriction twice, first to bound a diagonal
transfer parameter and then to return to the axial spectrum with the
next component fixed. The resulting loss will be small enough for all
components to contribute in the limit.

\newpage
\section{Why two changes of plane suffice for one component}\label{sec:step}

\subsection{What a separate estimate misses}
Sokal combined the axial and diagonal representations to bound a Fourier derivative \cite[p.~330, Remark~2, and
p.~379, Remark~4 after Proposition~A.4, (A.31)]{Sokal1982}.
He attributed the argument to an unpublished manuscript
\cite[p.~390, entry~57]{Sokal1982}.

For the energy gap, the lattice gauge manuscript
\cite[Proposition~99.3, (1953), p.~739]{YM3I} uses a polynomial test. For a finite energy $E$ and one transverse
momentum component $p_i$, its inequality in our variables reads
$(1-\lambda)^2\ge\lambda|1-e^{\mathrm i p_i}|^2$. Thus
\begin{align*}
 \cosh E-1
 &=\frac{\lambda^{-1}-2+\lambda}{2}
 =\frac{(1-\lambda)^2}{2\lambda}\\
 &\ge\frac{|1-e^{\mathrm i p_i}|^2}{2}
 =1-\cos p_i .
\end{align*}
Yates proves this bound for the joint spectrum in three-dimensional
$\mathrm{SU}(2)$ gauge theory under diagonal reflection positivity,
using holomorphic continuation
\cite[Theorem~1, (4), p.~4, and \S\S3.2--3.3, pp.~6--9]{Yates2026}.
He points out that the argument extends to translation-invariant lattice
models with a positive transfer matrix and diagonal reflection positivity
\cite[p.~2, after (1)]{Yates2026}. Reperta Laboratory and Lara obtain it for $\mathrm{U}(1)$ and
$\mathrm{SU}(2)$ Wilson measures in the limit of tori in $d\ge3$ by
Runge's theorem \cite[Theorem~2, p.~2, and \S5, pp.~6--7]{Lara}.
Combining the separate inequalities gives
$\cosh E-1\ge\max_{1\le i<d}(1-\cos p_i)$, as in the two-component
comparison of \cite[p.~17]{Yates2026}.

\paragraph{Retaining the first component.}
Take $d\ge3$, $m_0=0$ and $p=(u,u,0,\ldots,0)$ with $0<|u|<\pi$.
For the list $(1,2)$ the first bound $s_1=1-\cos u$ is the maximum
above. By Theorem~\ref{thm:joint}, \eqref{rec},
\begin{align*}
 \frac{s_2}{s_1}
 &=1+\frac{4(\sqrt{1+s_1/2}-1)}{s_1}\\
 &=1+\frac{2}{1+\sqrt{1+s_1/2}}\ \longrightarrow\ 2
 \qquad(u\to0).
\end{align*}
In general, if the preceding bound on $\cosh E-1$ is $s\ge0$,
the loss in \eqref{rec} is
\begin{equation}\label{loss}
 \begin{aligned}
 s-4(\sqrt{1+s/2}-1)
 &=2\bigl((\sqrt{1+s/2})^2-1\bigr)-4(\sqrt{1+s/2}-1)\\
 &=2(\sqrt{1+s/2}-1)^2
 =\frac{s^2}{2(1+\sqrt{1+s/2})^2}\le\frac{s^2}{8}.
 \end{aligned}
\end{equation}
At fixed spacing the next bound decreases if $s>0$ and the new
component vanishes. On the physical scale the loss is of higher order than $s$.

\paragraph{Related questions.}
For a single nonnegative, normalized, positive definite kernel with
lattice symmetry and axial and diagonal site reflection positivity,
Qiu in dimension three \cite[Definition~1.1 and Theorem~B(i), p.~4]{Qiu}
and Hostetler in dimension two \cite[Definition~1.1 and
Theorem~1.2(a)--(b), p.~4]{Hostetler} prove rotation invariance of
subsequential scaling limits after normalization by sums over boxes.
Xu fixes the remaining real frequencies
and compares two lattice representations to bound the angular variation of
the Fourier transform of a summable square-symmetric kernel under reflection positivity \cite[Theorem~1.1, p.~1, and (2.1)--(2.3), p.~2]{Xu}.
Our estimate concerns spectral support at real momentum, with a
possibly different kernel at each spacing.

In the continuum, Proposition~4.1 of \cite[\S4.2, pp.~13--14]{RPM1}
compares two reflection spaces under translation invariance, a growth
bound and reflection positivity. It bounds the energy generator below
by the absolute value of one spatial momentum generator. Under the additional
hypotheses of Theorem~A, the authors also prove rotation covariance
away from coincident points \cite[pp.~1--3, Theorem~A and (7)--(8)]{RPM1}.
The four-dimensional gauge manuscript \cite[\S A.7.1, (A.liv)--(A.lv),
pp.~1297--1298]{YM4} obtains a componentwise lattice estimate. Its
Euclidean energy bound uses spatial rotation covariance in the continuum
\cite[Proposition~7.2, (7.xi), p.~1187]{YM4}. Our argument retains the
earlier momentum restrictions in both lattice comparisons.
Corollary~\ref{cor:scale} needs no limit of the field.

\subsection{The two ingredients}\label{sec:ingredients}
The first ingredient is an estimate on a single spectral parameter.
We adapt the integrated polynomial test on $[0,1]$ in
\cite[Lemma~99.2, (1952), pp.~738--739]{YM3I} to a pointwise test
on $[0,r]$. The endpoint $r$ records the preceding energy bound.

\begin{lemma}[Interval estimate]\label{lem:interval}
Let $0\le r\le1$ and $z\in\mathbb C$. Suppose that for every
complex polynomial $Q$,
\begin{equation}\label{test}
 |Q(z)|^2\le
 \max_{0\le x\le r}|Q(x)|\,\max_{|\zeta|\le1}|Q(\zeta)|.
\end{equation}
Then
\begin{equation}\label{lens}
 \sqrt r\,|1+z|^2\ge 2(1+r)|z|.
\end{equation}
\end{lemma}

\noindent Appendix~\ref{app:interval} proves Lemma~\ref{lem:interval}.

For $r=e^{-h}$ and $z=e^{-F+\mathrm i\phi}$ with $h,F\ge0$ and $\phi\in\mathbb R$,
Lemma~\ref{lem:interval} converts \eqref{test} into the energy bound
\begin{equation}\label{energy}
 \begin{aligned}
 \cosh F+\cos\phi
 &=\frac{1+2e^{-F}\cos\phi+e^{-2F}}{2e^{-F}}
 =\frac{|1+z|^2}{2|z|}\\
 &\ge\frac{1+r}{\sqrt r}
 =e^{h/2}+e^{-h/2}=2\cosh(h/2).
 \end{aligned}
\end{equation}

The second ingredient explains how to pass from the integrals obtained
by changing planes to individual points of the support.

\begin{lemma}[Roots of moments]\label{lem:root}
Let $\gamma$ be a finite positive measure on a compact metric space $X$
and $f:X\to[0,\infty)$ continuous. Then
\[
 \lim_{n\to\infty}\left(\int_X f^n\,d\gamma\right)^{1/n}
 =\max\bigl(\{0\}\cup f(\supp\gamma)\bigr).
\]
\end{lemma}
\begin{proof}
Denote the maximum by $R$. A countable base covers the complement of
$\supp\gamma$ by countably many open sets of measure zero. Thus when
$R=0$ every moment of positive order vanishes. Otherwise, for $0<t<R$ the open
set $\{f>t\}$ meets the support and has positive measure. For each
integer $n\ge1$,
\begin{align*}
 \int_X f^n\,d\gamma
 &=\int_{\supp\gamma} f^n\,d\gamma\le R^n\gamma(X),\\
 \int_X f^n\,d\gamma
 &\ge\int_{\{f>t\}} f^n\,d\gamma\ge t^n\gamma(\{f>t\}).
\end{align*}
Both $\gamma(\{f>t\})$ and $\gamma(X)$ are finite and positive.
Their $n$th roots tend to one, so
\[
 t\le\liminf_{n\to\infty}\left(\int_X f^n\,d\gamma\right)^{1/n}
 \le\limsup_{n\to\infty}\left(\int_X f^n\,d\gamma\right)^{1/n}\le R .
\]
Let $t\uparrow R$.
\end{proof}

\section{The joint spectrum}\label{sec:joint}
We now prove Theorem~\ref{thm:joint}. We will compare two representations
of $G$ at points that belong to both half-lattices.

\subsection{Semicharacters of a half-lattice}

We construct both representations at once, one for each site reflection.
The bond reflection ensures that the axial parameter is nonnegative.

Fix either site reflection $\theta$. Its half-lattice $S$ is closed
under addition, and $\sigma=-\theta$ is an additive involution of $S$.
Following \cite[Ch.~4, Definition~2.1]{BCR}, a \emph{semicharacter}
is a function $\chi:S\to\mathbb C$ such that for $s,t\in S$,
\[
 \chi(0)=1,\qquad
 \chi(s+t)=\chi(s)\chi(t),\qquad \chi(\sigma s)=\overline{\chi(s)}.
\]
For a site plane, \eqref{rp} says that $G|_S$ is positive definite
on this commutative semigroup with involution, since
$s-\theta t=s+\sigma t$. As $G$ is bounded, the representation
theorem of Lindahl and Maserick applies
\cite[Ch.~4, Theorem~2.8, p.~96, and notes, p.~141]{BCR}.
Appendix~\ref{app:characters} gives a direct construction that
incorporates the bond inequality.

\begin{lemma}\label{lem:characters}
There is a compact set $K$ of bounded semicharacters in the topology of pointwise
convergence and a probability measure $\kappa$ on $K$ such that
\begin{equation}\label{char-representation}
 G(s)=\int_K\chi(s)\,d\kappa(\chi)\qquad(s\in S).
\end{equation}
Every $\chi\in K$ satisfies $|\chi(s)|\le1$, with equality if $-s\in S$.
In the axial case $\chi(e_0)\in[0,1]$.
\end{lemma}

\paragraph{The axial spectrum.}
Apply Lemma~\ref{lem:characters} with $S=\{n\ge0\}$.
For each $\chi\in K$ put $\lambda=\chi(e_0)$ and choose the unique
$p_i\in\mathbb T$ with $e^{\mathrm i p_i}=\chi(e_i)$, possible since
$\pm e_i\in S$ for $1\le i<d$. Let $\mu$ be the image of $\kappa$
under the continuous map $\chi\mapsto(\lambda,p)$.
By time reversal and multiplicativity, for $n\in\mathbb Z$,
$y\in\mathbb Z^{d-1}$,
\begin{align*}
 G(n,y)&=G(|n|,y)\\
 &=\int_K\chi(e_0)^{|n|}\prod_{i=1}^{d-1}\chi(e_i)^{y_i}\,d\kappa(\chi)\\
 &=\int\lambda^{|n|}e^{\mathrm i p\cdot y}\,d\mu(\lambda,p).
\end{align*}
At $y=0$ these are nonnegative moments. Lemma~\ref{lem:root} applied
to the continuous coordinate $\lambda$ on the compact metric space
$[0,1]\times\mathbb T^{d-1}$ gives the root limit in \eqref{axial}
of Theorem~\ref{thm:joint}.

\subsection{Two evaluations of the same kernel}\label{sec:mixed}
For one step fix a transverse index $i$. Relabel $(n,y)$ as
$(n,x,y')$ with $x=y_i$ and $y'=(y_l)_{l\ne i}\in\mathbb Z^{d-2}$.
Here $l$ runs over $1,\ldots,d-1$ except $i$. For the axial measure
$\mu$ put $u=e^{\mathrm i p_i}$ and $w_l=e^{\mathrm i p_l}$.
Write $w^{y'}=\prod_{l\ne i}w_l^{y_l}$, with empty product one.

Use Lemma~\ref{lem:characters} again, now on $S=\{n+x\ge0\}$.
For $\chi$ in the resulting compact set put
\[
 \alpha=\chi(e_0),\qquad v=\chi(e_0-e_i),\qquad
 w_l=\chi(e_l)\quad(l\ne i,\ 1\le l<d).
\]
Since $\sigma e_0=e_i$, we have $\chi(e_i)=\bar\alpha$.
Both signs of $e_0-e_i$ and of each remaining step belong to $S$.
Thus $|\alpha|\le1$ and $|v|=|w_l|=1$.
Denote by $\nu$ the image of the diagonal measure $\kappa$ under
$\chi\mapsto(\alpha,v,w)$. The variables $w$ in the two measures
record precisely the same transverse directions.

As in the comparison of lattice translations in
\cite[\S5, (5)--(6), p.~6]{Lara}, we evaluate the same translations
in both representations. For integers $j,k\ge0$, the steps
$je_0+ke_i$ and $j(e_0+e_i)+k(e_0-e_i)$ lie in both half-lattices.
These two choices let us change planes in opposite directions.
Use Lemma~\ref{lem:characters}, \eqref{char-representation}, on
the diagonal half-lattice and Theorem~\ref{thm:joint}, \eqref{axial},
on the axial half-lattice. Multiplicativity gives
\begin{align*}
 G(j,k,y')
 &=\int\alpha^j\bar\alpha^k w^{y'}\,d\nu
 =\int\lambda^j u^k w^{y'}\,d\mu,\\
 G(j+k,j-k,y')
 &=\int |\alpha|^{2j}v^k w^{y'}\,d\nu\\
 &=\int\lambda^{j+k}u^{j-k}w^{y'}\,d\mu
 =\int(\lambda u)^j\overline{(\lambda u)^k}w^{y'}\,d\mu .
\end{align*}
For an integer $J\ge0$ and $c_0,\ldots,c_J\in\mathbb C$ define
$Q(z)=\sum_{j=0}^J c_j z^j$ for $z\in\mathbb C$. For $z,t\in\mathbb C$ the identity
\[
 \sum_{j,k=0}^J c_j\bar c_k\,z^j\bar t^k
 =\left(\sum_{j=0}^J c_jz^j\right)
   \overline{\left(\sum_{k=0}^J c_kt^k\right)}
 =Q(z)\overline{Q(t)}
\]
combines each pair of integrals. Since $u^k=\overline{(\bar u)^k}$
and $v^k=\overline{(\bar v)^k}$, taking finite linear combinations
of the monomials $w^{y'}$ gives, for every Laurent polynomial $W$ in $w$,
\begin{equation}\label{mixed}
 \begin{aligned}
 \int W(w)|Q(\alpha)|^2\,d\nu
   &=\int W(w)Q(\lambda)\overline{Q(\bar u)}\,d\mu,\\
 \int W(w)|Q(\lambda u)|^2\,d\mu
   &=\int W(w)Q(|\alpha|^2)\overline{Q(\bar v)}\,d\nu .
 \end{aligned}
\end{equation}

\subsection{Fixing the preceding momentum components}\label{sec:local}
To iterate \eqref{mixed} we need a pointwise test even when the prescribed
phases have zero probability. Choose a subset $I$ of the transverse
indices other than $i$ and fix complex numbers $\xi_l$ of modulus one
for $l\in I$. On the unit circles $\bar w_l=w_l^{-1}$, so
\[
 B(w)=\prod_{l\in I}\left(1-\frac{|w_l-\xi_l|^2}{4}\right)
\]
is a Laurent polynomial. Each factor lies in $[0,1]$.
Thus $B=1$ exactly when all the prescribed phases agree.

\newpage
\begin{lemma}[Fixing phases]\label{lem:fix}
Fix $0\le r\le1$. In both parts consider only points with $B=1$.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item[(i)] If $\lambda\le r$ on $\supp\mu$, then at every point
of $\supp\nu$ the test \eqref{test} of Lemma~\ref{lem:interval}
holds for $z=\alpha$.
\item[(ii)] If $|\alpha|^2\le r$ on $\supp\nu$, then at every point
of $\supp\mu$ the same test holds for $z=\lambda u$.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix a complex polynomial $Q$. On the full supports in the two lines of \eqref{mixed}, use
the following measures $\gamma,\delta$ and arguments $z,a,b$.
\[
 (\gamma,\delta,z,a,b)=
 \begin{cases}
  (\nu,\mu,\alpha,\lambda,\bar u)&\text{in (i)},\\
  (\mu,\nu,\lambda u,|\alpha|^2,\bar v)&\text{in (ii)}.
 \end{cases}
\]
Both supports are compact. Put
\[
 g=|Q(a)\overline{Q(b)}|,\qquad
 C=\max_{0\le x\le r}|Q(x)|\,\max_{|\zeta|\le1}|Q(\zeta)|.
\]
On $\supp\delta$ where $B=1$, we have $g\le C$ since $a\in[0,r]$ and $|b|=1$.
For any $\epsilon>0$, the open sets $\{B^N g<C+\epsilon\}$,
indexed by integers $N\ge1$, increase and cover $\supp\delta$.
Indeed $B^Ng\to0$ at every point with $B<1$. A finite subcover
therefore gives one $N$ valid on the entire support.

For each integer $n\ge1$ use $W=B^{Nn}$ and the polynomial $Q^n$
in \eqref{mixed}. The left integral is nonnegative and $\delta$ is a probability measure. Hence
\begin{align*}
 \int (B^N|Q(z)|^2)^n\,d\gamma
 &=\left|\int B^{Nn}Q(a)^n\overline{Q(b)^n}\,d\delta\right|\\
 &\le\int(B^Ng)^n\,d\delta
 \le (C+\epsilon)^n .
\end{align*}
By Lemma~\ref{lem:root}, $B^N|Q(z)|^2\le C+\epsilon$ on $\supp\gamma$. At $B=1$ this gives $|Q(z)|^2\le C+\epsilon$ independently
of $N$. Let $\epsilon\downarrow0$.
\end{proof}

\subsection{Adding one component}\label{sec:add}
Suppose $\cosh E-1\ge s$ for some finite $s\ge0$ on the axial
support at the prescribed phases. Write $h=\acosh(1+s)$,
so $\lambda\le e^{-h}$. Apply Lemma~\ref{lem:fix}(i) to the first
line of \eqref{mixed} with $r=e^{-h}$. For $\alpha\ne0$ write
$\alpha=|\alpha|e^{\mathrm i\phi}$ with $\phi\in\mathbb R$.
Lemma~\ref{lem:interval} in the form \eqref{energy} gives
\begin{align*}
 \cosh(-\log|\alpha|)
 &\ge 2\cosh(h/2)-\cos\phi\\
 &\ge 2\cosh(h/2)-1.
\end{align*}
Choose $b\ge0$ with $\cosh b=2\cosh(h/2)-1$.
By monotonicity on $[0,\infty)$, $-\log|\alpha|\ge b$ and
$|\alpha|^2\le e^{-2b}$ on the diagonal support at these phases,
including $\alpha=0$.

Apply Lemma~\ref{lem:fix}(ii) to the second line of \eqref{mixed}
with $r=e^{-2b}$. For $\lambda>0$, we have
$\lambda u=e^{-E+\mathrm i p_i}$. Using \eqref{energy} again and
$2\cosh^2(h/2)=1+\cosh h$, we obtain
\begin{align*}
 \cosh E-1
 &\ge 2\cosh b-\cos p_i-1\\
 &=4\cosh(h/2)-3-\cos p_i\\
 &=4\sqrt{(1+\cosh h)/2}-3-\cos p_i\\
 &=1-\cos p_i+4\bigl(\sqrt{1+s/2}-1\bigr).
\end{align*}
The new bound holds also at $\lambda=0$.

Fix a target momentum $p$ and a list as in Theorem~\ref{thm:joint}.
For $0\le j\le k$ we claim the bound $\cosh E-1\ge s_j$ at every
$(\lambda,q)\in\supp\mu$ with $q_{i_l}=p_{i_l}$ for $1\le l\le j$.
For $j=0$, \eqref{axial} gives $\lambda\le e^{-m}\le e^{-m_0}$.
For $1\le j\le k$ take $i=i_j$ and prescribe $\xi_l=e^{\mathrm i p_l}$
for $l\in I=\{i_1,\ldots,i_{j-1}\}$. Distinctness gives $i\notin I$.
By induction $s=s_{j-1}$ is valid on $\supp\mu$ where $B=1$.
Restricting further to $q_i=p_i$, the two changes of plane give
\[
 \cosh E-1\ge 1-\cos q_i+4\bigl(\sqrt{1+s_{j-1}/2}-1\bigr)=s_j
\]
by \eqref{rec}. Taking $j=k$, $q=p$ and using monotonicity of $\acosh$
proves Theorem~\ref{thm:joint}.
\hfill$\square$

\section{The energy at each momentum}\label{sec:point}
How can the joint bound control a single momentum $p$ if the set
$[0,1]\times\{p\}$ has zero $\mu$-measure? To prove
Theorem~\ref{thm:point} we concentrate positive measures near $p$
and identify their limiting moments by Fourier series.

\paragraph{Absolute summability.}
Assume $m>0$ and put $R=e^{-m}<1$. For $(n,y)\in\mathbb Z^d$ write
$\|y\|_1=\sum_{i=1}^{d-1}|y_i|$. Theorem~\ref{thm:joint}, \eqref{axial}, gives
\[
 |G(n,y)|=\left|\int\lambda^{|n|}e^{\mathrm i p\cdot y}\,d\mu\right|
 \le\int\lambda^{|n|}\,d\mu\le R^{|n|}.
\]
Exchanging time with each transverse coordinate gives the bounds
$R^{|y_i|}$. Multiplying all $d$ bounds yields
\begin{align*}
 |G(n,y)|^d&\le R^{|n|}\prod_{i=1}^{d-1}R^{|y_i|}
               =R^{|n|+\|y\|_1},\\
 \sum_{(n,y)\in\mathbb Z^d}|G(n,y)|
 &\le\sum_{(n,y)\in\mathbb Z^d}(R^{1/d})^{|n|+\|y\|_1}
 =\left(1+2\sum_{j=1}^\infty R^{j/d}\right)^d
 =\left(\frac{1+R^{1/d}}{1-R^{1/d}}\right)^d.
\end{align*}

\paragraph{From a joint measure to a measure at $p$.}
Fix $p\in\mathbb T^{d-1}$ and write $q$ for the momentum variable of $\mu$.
For $0\le r<1$ and $t\in\mathbb T$, absolute convergence gives
\begin{equation}\label{point-geometric}
\begin{aligned}
 \sum_{j\in\mathbb Z} r^{|j|}e^{\mathrm i jt}
 &=\frac{1}{1-re^{\mathrm i t}}+\frac{1}{1-re^{-\mathrm i t}}-1\\
 &=\frac{2-2r\cos t-(1-2r\cos t+r^2)}{|1-re^{\mathrm i t}|^2}
 =\frac{1-r^2}{|1-re^{\mathrm i t}|^2}.
\end{aligned}
\end{equation}
Use the product of these Poisson kernels for the unit disk
\cite[(1.9.34) with radius one]{DLMF},
\[
 K_r(q-p)=\prod_{i=1}^{d-1}\frac{1-r^2}{|1-re^{\mathrm i (q_i-p_i)}|^2}
 =\sum_{y\in\mathbb Z^{d-1}}r^{\|y\|_1}e^{\mathrm i (q-p)\cdot y}>0 .
\]
The series converges uniformly by the summable majorant $r^{\|y\|_1}$.
For integers $n\ge0$ and $x\in\mathbb Z^{d-1}$, integrate term by term
and use Theorem~\ref{thm:joint}, \eqref{axial}. Dominated convergence
\cite[Theorem~3.31 and p.~157 after 6.22]{Axler} applies to the resulting sum because
$\sum_y|G(n,x+y)|<\infty$. Thus
\begin{equation}\label{point-moments}
\begin{aligned}
 \int \lambda^n e^{\mathrm i q\cdot x}K_r(q-p)\,d\mu
 &=\sum_{y\in\mathbb Z^{d-1}}r^{\|y\|_1}G(n,x+y)e^{-\mathrm i p\cdot y}\\
 &\xrightarrow{r\uparrow1}
 \sum_{y\in\mathbb Z^{d-1}}G(n,x+y)e^{-\mathrm i p\cdot y}
 = e^{\mathrm i p\cdot x}H_n(p).
\end{aligned}
\end{equation}
The mass $M_r=\int K_r(q-p)\,d\mu$ is positive, since $K_r>0$
and $\mu$ is a probability measure. By \eqref{point-moments} at
$n=0$, $x=0$, we have $M_r\to H_0(p)$. The measures
$d\pi_r=K_r(q-p)\,d\mu/M_r$ are probabilities on the compact
Hausdorff space $\supp\mu$. By \cite[Ch.~2, Corollary~4.7]{BCR} they
converge weakly along a subnet as $r\uparrow1$, say to $\pi_*$. Put
$\eta_p=H_0(p)\pi_*$. For every continuous $f$ on $\supp\mu$,
with limits along this subnet,
\begin{align*}
 \int f\,d\eta_p
 &=H_0(p)\int f\,d\pi_*\\
 &=\lim_{r\uparrow1}M_r\int f\,d\pi_r
 =\lim_{r\uparrow1}\int fK_r(q-p)\,d\mu .
\end{align*}
Thus $\int\lambda^n e^{\mathrm i q\cdot x}\,d\eta_p
=e^{\mathrm i p\cdot x}H_n(p)$ by \eqref{point-moments}.
For the $i$th transverse unit vector $e_i$, use $x=0,e_i$ at $n=0$ to get
\[
 \int (1-\cos(q_i-p_i))\,d\eta_p
 =H_0(p)-\Re\!\left(e^{-\mathrm i p_i}e^{\mathrm i p_i}H_0(p)\right)=0 .
\]
Each integrand is continuous and nonnegative. Hence $q=p$ on
$\supp\eta_p$. Projecting $\eta_p$ onto $\lambda$ gives a measure
$\sigma_p$ on $[0,R]$ with $H_n(p)=\int\lambda^{|n|}\,d\sigma_p\ge0$
for all $n\in\mathbb Z$, by \eqref{point-moments} and time reversal.
The compact projection of $\supp\eta_p$ carries all the mass of
$\sigma_p$. In particular,
\[
 \supp\sigma_p\subseteq\{\lambda:(\lambda,p)\in\supp\mu\}.
\]
Only this inclusion is needed. By Lemma~\ref{lem:root} applied to
$\lambda$ on $[0,R]$,
\begin{equation}\label{point-rate}
 r_p:=\lim_{n\to\infty}H_n(p)^{1/n}
 =\max(\{0\}\cup\supp\sigma_p)\le R .
\end{equation}
Since $-\log$ is decreasing, for each list in Theorem~\ref{thm:joint} we obtain
\begin{equation}\label{fiber}
 -\log r_p\ge\inf\{-\log\lambda:(\lambda,p)\in\supp\mu\}
 \ge \acosh(1+s_k).
\end{equation}

\paragraph{From moments to Sokal's representation.}
For $0\le\lambda\le1$ put $z(\lambda)=2\lambda/(1+\lambda^2)$.
Let $\tau$ be the image of $(1-\lambda^2)d\sigma_p/(1+\lambda^2)$
under this map. Since $\sum_{n\in\mathbb Z}R^{|n|}<\infty$ and
$\sigma_p$ is finite, we may integrate the series in
\eqref{point-geometric} term by term. For $t\in\mathbb T$,
\begin{equation}\label{st}
\begin{aligned}
 \widehat G(t,p)
 &=\int\sum_{n\in\mathbb Z}\lambda^{|n|}e^{-\mathrm i nt}\,d\sigma_p\\
 &=\int\frac{1-\lambda^2}{1+\lambda^2-2\lambda\cos t}\,d\sigma_p\\
 &=\int\frac{1-\lambda^2}{1+\lambda^2}
       \frac{d\sigma_p}{1-z(\lambda)\cos t}
 =\int_{[0,1]}\frac{d\tau(z)}{1-z\cos t}.
\end{aligned}
\end{equation}
For $0\le\lambda\le R$, we have $1-z(\lambda)=(1-\lambda)^2/(1+\lambda^2)>0$.
For $0<\lambda\le R$ the change of variables to Sokal's parameter $a$ is
\[
 a=\frac{1}{z(\lambda)}-1
 =\frac{1+\lambda^2}{2\lambda}-1
 =\cosh(-\log\lambda)-1.
\]
Let $\rho_p$ be the image of $z^{-1}d\tau$ on $(0,1)$ under $a=1/z-1$.
The mass $c_p=\tau(\{0\})=\sigma_p(\{0\})$ contributes only at time zero
\cite[p.~330, Remark~1]{Sokal1982}. Splitting off that atom gives
\eqref{sokal-rep} of Theorem~\ref{thm:point},
\begin{align*}
 \widehat G(t,p)
 &=c_p+\int_{(0,1)}\frac{z^{-1}\,d\tau(z)}{1/z-\cos t}\\
 &=c_p+\int_{(0,\infty)}\frac{d\rho_p(a)}{1+a-\cos t}.
\end{align*}

\paragraph{Why the energy gap is independent of the representation.}
Take any representation \eqref{sokal-rep} of Theorem~\ref{thm:point}
with constant $\widetilde c_p$ and measure $\widetilde\rho_p$. Form $\widetilde\tau$ by
sending $(1+a)^{-1}d\widetilde\rho_p(a)$ to $z=(1+a)^{-1}$ and adding
mass $\widetilde c_p$ at zero. Then
\begin{align*}
 \int_{[0,1]}\frac{d\widetilde\tau(z)}{1-z\cos t}
 &=\widetilde c_p+\int_{(0,\infty)}
     \frac{(1+a)^{-1}}{1-(1+a)^{-1}\cos t}\,d\widetilde\rho_p(a)\\
 &=\widetilde c_p+\int_{(0,\infty)}
     \frac{d\widetilde\rho_p(a)}{1+a-\cos t}=\widehat G(t,p).
\end{align*}
At $t=\pi/2$ this gives finite mass $\widehat G(\pi/2,p)$.
For either $\gamma=\tau$ or $\gamma=\widetilde\tau$ and $|u|<1$,
$\sum_{j\ge0}|u|^j$ bounds the absolute series uniformly in $z$. Hence
\[
 \widehat G(\arccos u,p)
 =\int\sum_{j=0}^\infty z^ju^j\,d\gamma(z)
 =\sum_{j=0}^\infty u^j\int z^j\,d\gamma(z).
\]
Differentiating at the center of this convergent power series
\cite[Eq.~(1.9.63)]{DLMF} gives, for every integer $j\ge0$,
\[
 \int z^j\,d\widetilde\tau(z)
 =\frac{1}{j!}\left.\frac{d^j}{du^j}\widehat G(\arccos u,p)\right|_{u=0}
 =\int z^j\,d\tau(z).
\]
The weight $(1-\lambda^2)/(1+\lambda^2)$ is positive and continuous
on $[0,R]$. The map $z$ is strictly increasing on $[0,1]$, since
$z'(\lambda)=2(1-\lambda^2)/(1+\lambda^2)^2>0$ for $\lambda<1$.
Thus $z$ maps the compact support of $\sigma_p$ onto that of $\tau$.
By Lemma~\ref{lem:root} for the coordinate on $[0,1]$, then
\eqref{point-rate} and $z(0)=0$,
\begin{align*}
 \max(\{0\}\cup\supp\widetilde\tau)
 &=\max(\{0\}\cup\supp\tau)\\
 &=\max(\{0\}\cup z(\supp\sigma_p))=z(r_p).
\end{align*}
Since $r_p\le R<1$, this maximum is less than one.
The positive weight and the homeomorphism $a\mapsto (1+a)^{-1}$
from $(0,\infty)$ onto $(0,1)$ carry $\supp\widetilde\rho_p$ onto
$\supp\widetilde\tau\cap(0,1)$. For every finite $L\ge0$, the energy gap computed using
$\widetilde\rho_p$ therefore satisfies
\begin{align*}
 \omega(p)\ge L
 &\iff 1+a\ge\cosh L\quad\text{for all }a\in\supp\widetilde\rho_p\\
 &\iff z(r_p)\le 1/\cosh L
 =\frac{2e^{-L}}{1+e^{-2L}}=z(e^{-L})\\
 &\iff r_p\le e^{-L}.
\end{align*}
Together with \eqref{point-rate} and \eqref{fiber} this gives
\[
 \omega(p)=-\log r_p\ge\max\{m,\acosh(1+s_k)\}.
\]
This proves \eqref{omega} and the support threshold in
Theorem~\ref{thm:point}. If $r_p=0$, then
$\supp\widetilde\tau\subseteq\{0\}$, so $\widetilde\rho_p=0$
and $\omega(p)=+\infty$.
\hfill$\square$

\newpage
\section{The limit in physical units}\label{sec:physical}
The loss in \eqref{loss} is quadratic in the preceding bound.
We now show that, after rescaling, each component contributes its
full square to the squared energy bound.

\begin{proof}[Proof of Corollary~\ref{cor:scale}]
Use Theorem~\ref{thm:joint}, \eqref{rec}, with $p=\ell P$ and
$m_0=m_0(\ell)$. For $x\ge0$, integration of $1\le\cosh t\le e^x$
over $0\le t\le x$ gives $x\le\sinh x\le xe^x$. Hence
\begin{equation}\label{cosh-bounds}
 \frac{x^2}{2}\le 2\sinh^2(x/2)=\cosh x-1\le\frac{x^2 e^x}{2}.
\end{equation}
Since $m_0/\ell\to M$, we have $m_0\to0$. At the initial step,
\[
 \frac12\left(\frac{m_0}{\ell}\right)^2
 \le\frac{s_0}{\ell^2}
 =\frac{\cosh m_0-1}{\ell^2}
 \le\frac12\left(\frac{m_0}{\ell}\right)^2 e^{m_0}.
\]
Thus $s_0/\ell^2\to M^2/2$.

Let $1\le j\le d-1$. Suppose $s_{j-1}/\ell^2$ tends to
$(M^2+\sum_{l=1}^{j-1}P_{i_l}^2)/2$, with empty sum zero.
The new component contributes
\[
 \frac{1-\cos(\ell P_{i_j})}{\ell^2}
 =2\left(\frac{\sin(\ell P_{i_j}/2)}{\ell}\right)^2
 \longrightarrow \frac{P_{i_j}^2}{2}
\]
by the derivative of sine at zero. For the preceding components,
\eqref{rec} and \eqref{loss} give
\begin{align*}
 0\le
 \frac{s_{j-1}+1-\cos(\ell P_{i_j})-s_j}{\ell^2}
 &=\frac{s_{j-1}-4(\sqrt{1+s_{j-1}/2}-1)}{\ell^2}\\
 &\le\frac{\ell^2}{8}\left(\frac{s_{j-1}}{\ell^2}\right)^2
 \longrightarrow 0 .
\end{align*}
Subtracting this loss proves the induction step,
\begin{align*}
 \lim_{\ell\downarrow0}\frac{s_j}{\ell^2}
 &=\lim_{\ell\downarrow0}\frac{s_{j-1}}{\ell^2}+\frac{P_{i_j}^2}{2}\\
 &=\frac12\left(M^2+\sum_{l=1}^j P_{i_l}^2\right).
\end{align*}

In particular $s_{d-1}\to0$, so $D=\acosh(1+s_{d-1})\to0$.
Using \eqref{cosh-bounds} at $x=D$ gives
\begin{align*}
 \frac{D^2}{2}&\le s_{d-1}\le\frac{D^2 e^D}{2},\\
 e^{-D/2}\sqrt{\frac{2s_{d-1}}{\ell^2}}
 &\le\frac{D}{\ell}\le\sqrt{\frac{2s_{d-1}}{\ell^2}} .
\end{align*}
Both bounds tend to $\sqrt{M^2+|P|^2}$, including when $M=0$ and $P=0$.
Theorem~\ref{thm:point}, \eqref{omega}, now gives
\[
 \liminf_{\ell\downarrow0}\frac{\omega_\ell(\ell P)}{\ell}
 \ge\lim_{\ell\downarrow0}\frac{D}{\ell}=\sqrt{M^2+|P|^2}.
\]
\end{proof}

For $d\ge3$, $P=(1,1,0,\ldots,0)$ and $M=0$, the limiting bound
in the opening example is $\sqrt{1^2+1^2}=\sqrt2$. Holding the first
component fixed during the second comparison is what preserves its
contribution in the limit. This proves Sokal's spectral assertion for
two-point functions. Rotation invariance of a limiting field is a
separate question.

\paragraph{Formal verification and authorship.}
The Lean~4 formalization starts with the kernel hypotheses of
Section~\ref{sec:hyp}. The declarations \texttt{paper\_joint} and
\texttt{paper\_lattice} give the joint and fixed-momentum bounds,
the latter in the compact variable of \eqref{st}.
The declarations \texttt{paper\_bound\_limit}, \texttt{sokal\_massive}
and \texttt{sokal\_conjecture} give the limit of the explicit bound
and the two lower limits. Lean uses a rescaled recurrence for
the limit of the bound. Here we use \eqref{loss} directly.
The application to Sokal's scalar field
is proved in Section~\ref{sec:hyp}. OpenAI's GPT-6.3 Astra assisted with the
argument, literature search and writing, and GPT-6.2 Sol with
drafting and checking proofs and citations.

\newpage
\appendix
\section{Proof of the interval estimate}\label{app:interval}
We prove Lemma~\ref{lem:interval} by transforming the interval and the
test point together. If the estimate failed, each transformation would
amplify the failure until even the linear polynomial contradicted it.

\begin{proof}[Proof of Lemma~\ref{lem:interval}]
Taking $Q(\zeta)=\zeta$ in \eqref{test} gives $|z|^2\le r$.
For $z=0$ the right side of \eqref{lens} vanishes, and this includes
$r=0$. First suppose $0<r<1$ and $z\ne0$.

\paragraph{Shortening the interval.}
For $0\le c<1$ and $|\zeta|\le1$ put
$B_c(\zeta)=\zeta(c-\zeta)/(1-c\zeta)$. Since $|c\zeta|<1$ and
\begin{equation}\label{interval:disk}
 \begin{aligned}
 |1-c\zeta|^2-|c-\zeta|^2
 &=1-2c\Re\zeta+c^2|\zeta|^2-c^2+2c\Re\zeta-|\zeta|^2\\
 &=(1-c^2)(1-|\zeta|^2)\ge0,
 \end{aligned}
\end{equation}
we have $|B_c(\zeta)|\le|\zeta|$. Set
$u=r/(1+\sqrt{1-r^2})$ and $r'=u^2$. Then $0<u<r<1$,
so $0<r'<r$. For $0\le x\le r$ we have $B_r(x)\ge0$ and
\begin{align*}
 r(1+u^2)&=r\,\frac{(1+\sqrt{1-r^2})^2+r^2}{(1+\sqrt{1-r^2})^2}\\
 &=\frac{2r}{1+\sqrt{1-r^2}}=2u,\\
 r'-B_r(x)&=\frac{u^2-r(1+u^2)x+x^2}{1-rx}\\
 &=\frac{(x-u)^2}{1-rx}\ge0 .
\end{align*}
Thus $B_r$ maps $[0,r]$ into $[0,r']$. To use $Q\circ B_r$ in
\eqref{test}, for each integer $N\ge0$ take the polynomial
$P_N(\zeta)=\zeta(r-\zeta)\sum_{j=0}^N(r\zeta)^j$. For $|\zeta|\le1$,
the finite geometric sum gives
\begin{align*}
 |B_r(\zeta)-P_N(\zeta)|
 &=|B_r(\zeta)|\,|1-(1-(r\zeta)^{N+1})|\\
 &=|B_r(\zeta)|\,|r\zeta|^{N+1}\le r^{N+1}.
\end{align*}
Since $|P_N|\le 1+r^{N+1}\le2$, uniform continuity of $Q$ on
$|\zeta|\le2$ gives $Q\circ P_N\to Q\circ B_r$ uniformly on the unit disk.
The maxima change by at most the uniform error. Passing to the
limit in \eqref{test} and using both inclusions gives
\begin{align*}
 |Q(B_r(z))|^2
 &\le\max_{0\le x\le r}|Q(B_r(x))|\,
      \max_{|\zeta|\le1}|Q(B_r(\zeta))|\\
 &\le\max_{0\le x\le r'}|Q(x)|\,\max_{|\zeta|\le1}|Q(\zeta)|.
\end{align*}
Hence $(r',B_r(z))$ also satisfies \eqref{test}.

\paragraph{Following a possible violation.}
For $0<r<1$ put $c_r=2\sqrt r/(1+r)$ and, for $z\ne0$,
$L_r(z)=c_r(1+z)^2/(4z)$. Then \eqref{lens} says $|L_r(z)|\ge1$.
We have $c_{r'}=2u/(1+u^2)=r$ and
$1-c_r^2=((1-r)/(1+r))^2$, so $c_r$ increases with $r$ and is
strictly below one. Suppose $|L_r(z)|<1$.
Since $|c_r L_r(z)|<1$, the first expression below cannot vanish.
\begin{align*}
 1-c_rL_r(z)
 &=\frac{(1+r)^2z-r(1+z)^2}{(1+r)^2z}
 =\frac{(z-r)(1-rz)}{(1+r)^2z}\ne0,\\
 c_r-L_r(z)&=c_r\,\frac{4z-(1+z)^2}{4z}
 =-c_r\,\frac{(1-z)^2}{4z}.
\end{align*}
In particular $z\ne r$ and $B_r(z)\ne0$. Since
$1+B_r(z)=(1-z^2)/(1-rz)$, we obtain
\begin{equation}\label{interval:iteration}
 \begin{aligned}
 L_{r'}(B_r(z))
 &=\frac{r(1-z^2)^2}{4(1-rz)^2}\,\frac{1-rz}{z(r-z)}\\
 &=\frac{r(1-z^2)^2}{4z(r-z)(1-rz)}\\
 &=-\frac{c_r^2(1+z)^2(1-z)^2}{16z^2}
         \frac{(1+r)^2z}{(z-r)(1-rz)}\\
 &=L_r(z)\,\frac{c_r-L_r(z)}{1-c_rL_r(z)}
 =B_{c_r}(L_r(z)).
 \end{aligned}
\end{equation}

\newpage
Start at $(r_0,z_0)=(r,z)$ and set $\beta=|L_{r_0}(z_0)|<1$.
By \eqref{interval:disk} the continuous function
$|(c-\zeta)/(1-c\zeta)|$ has maximum $q<1$ on the compact set
$0\le c\le c_{r_0}$, $|\zeta|\le\beta$. For integers $n\ge0$
obtain $(r_{n+1},z_{n+1})$ from $(r_n,z_n)$ by the substitution
$(r,z)\mapsto(r',B_r(z))$. Each step preserves \eqref{test},
decreases $r_n$ and keeps $z_{n+1}\ne0$. Indeed,
\eqref{interval:iteration} gives inductively
\[
 |L_{r_{n+1}}(z_{n+1})|
 \le q|L_{r_n}(z_n)|\le q^{n+1}\beta<1.
\]
But $|z_n|\le\sqrt{r_n}$ by \eqref{test} with $Q(\zeta)=\zeta$.
The reverse triangle inequality now gives
\begin{align*}
 |L_{r_n}(z_n)|
 &=\frac{\sqrt{r_n}|1+z_n|^2}{2(1+r_n)|z_n|}\\
 &\ge\frac{(1-\sqrt{r_n})^2}{2(1+r_n)}
 \ge\frac{(1-\sqrt{r_0})^2}{4}>0 .
\end{align*}
This contradicts $q^n\beta\to0$ and proves \eqref{lens} for $r<1$.

For $r=1$ and $0<\rho<1$, applying \eqref{test} to $Q(\rho\,\cdot)$ gives
\begin{align*}
 |Q(\rho z)|^2&\le\max_{0\le x\le\rho}|Q(x)|\,
 \max_{|\zeta|\le\rho}|Q(\zeta)|\\
 &\le\max_{0\le x\le\rho}|Q(x)|\,\max_{|\zeta|\le1}|Q(\zeta)|.
\end{align*}
Apply \eqref{lens} to $(\rho,\rho z)$ and let $\rho\uparrow1$.
\end{proof}
\section{Proof of the semicharacter representation}\label{app:characters}
In Lemma~\ref{lem:characters} the main issue is multiplicativity.
We use the extreme point argument for translations
\cite[Ch.~4, proof of Theorem~2.6, pp.~94--95]{BCR}, with a family of
tests that keeps the axial bond constraint in the same convex set.

\begin{proof}[Proof of Lemma~\ref{lem:characters}]
\emph{Positive tests.}
Take $b_0=0$ for either reflection, allowing also $b_0=e_0$ in the
axial case. For $v\in S$ put $b=b_0+v+\sigma v$. Fix an integer $N\ge1$,
points $s_1,\ldots,s_N\in S$ and coefficients $c_1,\ldots,c_N\in\mathbb C$.
The reflection $a\mapsto b_0+\theta a$ is the site reflection when
$b_0=0$ and the axial bond reflection otherwise. The points
$a_j=s_j+v+b_0$ belong to its half-lattice. Since $\theta b_0=-b_0$,
\begin{align*}
 a_j-(b_0+\theta a_k)
 &=s_j+v+b_0-b_0+\sigma s_k+\sigma v+b_0\\
 &=b+s_j+\sigma s_k .
\end{align*}
Reflection positivity therefore gives, for $f=G|_S$,
\begin{equation}\label{char-matrix}
 \sum_{j,k=1}^N c_j\overline{c_k}\,f(b+s_j+\sigma s_k)\ge0 .
\end{equation}

Write $T_s f(t)=f(t+s)$ for $s,t\in S$. For $|c|=1$ put
\[
 d_s=s+\sigma s,\qquad A_{s,c}=cT_s+\bar c T_{\sigma s},\qquad
 D_{s,c}=I+A_{s,c}+T_{d_s},
\]
where $I$ is the identity. If $f$ satisfies \eqref{char-matrix},
so does $D_{s,c}f$. Indeed, append the points $s_j+s$ with coefficients
$c c_j$. For $t=b+s_j+\sigma s_k$, the four terms multiplying
$c_j\overline{c_k}$ sum to
\[
 f(t)+cf(t+s)+\bar c f(t+\sigma s)+|c|^2f(t+d_s)=(D_{s,c}f)(t).
\]
Let $\mathcal C$ consist of the bounded functions $f:S\to\mathbb C$
with $f(0)=1$ and
$(Df)(b)\in[0,\infty)$ for every such $b$ and every finite product $D$
of these operators, including $I$. Iterating the preceding argument
and taking $N=1$, $s_1=0$, $c_1=1$ proves that $G|_S\in\mathcal C$.

\emph{A uniform bound.}
For $f\in\mathcal C$ set $g=Df$. Fix $s$ and $b$ as above. The real sequence
$u_n=g(b+nd_s)$, $n\ge0$, is bounded since $g$ is a finite linear
combination of translates of $f$. Its arguments are allowed test points
by replacing $v$ with $v+ns$. Since $\sigma d_s=d_s$,
\begin{align*}
 (u_{n+2}-u_{n+1})-(u_{n+1}-u_n)
 &=\big[(I-2T_{d_s}+T_{2d_s})g\big](b+nd_s)\\
 &=(D_{d_s,-1}g)(b+nd_s)\ge0 .
\end{align*}
The successive differences are nondecreasing. Hence for $n\ge1$,
\[
 u_n=u_0+\sum_{j=0}^{n-1}(u_{j+1}-u_j)\ge u_0+n(u_1-u_0).
\]
Boundedness gives $u_1\le u_0$.
The tests $(D_{s,\pm c}g)(b)=g(b)+g(b+d_s)\pm(A_{s,c}g)(b)\ge0$
now imply
\begin{equation}\label{char-shift}
 (A_{s,c}g)(b)\in\mathbb R,\qquad
 |(A_{s,c}g)(b)|\le g(b)+g(b+d_s)\le 2g(b).
\end{equation}
At $b=0$ with $D=I$, the numbers
$u=(A_{s,1}f)(0)$ and $v'=(A_{s,\mathrm i}f)(0)$ are real and
bounded in modulus by $2$. Hence
\[
 f(s)=\tfrac12(u-\mathrm i v'),\qquad
 f(\sigma s)=\tfrac12(u+\mathrm i v')=\overline{f(s)},\qquad |f(s)|\le2 .
\]
The convex set $\mathcal C$ is cut out in the product of
closed disks of radius $2$ by closed conditions on finitely many
coordinates per test. Hence the set is compact by Tychonoff's theorem
\cite[Theorem~37.3]{Munkres}.

\emph{Extreme points of $\mathcal C$.}
Fix $s\in S$, $|c|=1$ and $A=A_{s,c}$. For $f\in\mathcal C$ put
$f_\pm=f\pm\frac14(Af-(Af)(0)f)$. Both functions are bounded and
$f_\pm(0)=1$. All translations commute, so by \eqref{char-shift}
the change in each test is real and satisfies
\begin{align*}
 |(Df_\pm)(b)-g(b)|
 &=\tfrac14|(Ag)(b)-(Af)(0)g(b)|\\
 &\le\tfrac14\bigl(2g(b)+2g(b)\bigr)=g(b).
\end{align*}
Thus $f_\pm\in\mathcal C$. If $f$ is extreme in $\mathcal C$, $f=(f_++f_-)/2$
forces $Af=(Af)(0)f$. For $s,t\in S$ this gives
\begin{align*}
 f(t+s)&=\tfrac12\big[(A_{s,1}f)(t)-\mathrm i(A_{s,\mathrm i}f)(t)\big]\\
 &=\tfrac12\big[(A_{s,1}f)(0)-\mathrm i(A_{s,\mathrm i}f)(0)\big]f(t)
 =f(s)f(t).
\end{align*}

Let $K$ be the set of multiplicative elements of $\mathcal C$. The multiplication
identities are closed, so $K$ is compact. In the real Hausdorff
locally convex product $\mathbb C^S$, $\mathcal C$ is nonempty,
compact and convex. As $K$ contains every extreme point of $\mathcal C$,
Krein--Milman identifies $\mathcal C$ with the closed convex hull of $K$
\cite[Ch.~2, Theorem~5.5]{BCR}. Since $K$ and its closed convex
hull are compact, we can represent $G|_S$ as the barycenter of a
probability measure $\kappa$ on $K$ \cite[Ch.~2, Proposition~5.3]{BCR}.
Applying the continuous real linear functionals
$f\mapsto\Re f(s)$ and $f\mapsto\Im f(s)$ gives
\eqref{char-representation}.

Finally, $|\chi(s)|^n=|\chi(ns)|\le2$ for all positive integers $n$,
so $|\chi(s)|\le1$. For $-s\in S$ the identity
$\chi(s)\chi(-s)=\chi(0)=1$ forces equality. The axial test
$b_0=e_0$, $v=0$, $D=I$ gives $\chi(e_0)\ge0$.
\end{proof}

\end{document}